\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,tikz,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Prime counts just beyond the square root and a cubic bound for the mean absolute error},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\wh}{\widehat}
\newcommand{\ov}{\overline}
\newcommand{\Kl}{\mathrm{Kl}}

\newcommand{\PP}{\mathbb P}
\newcommand{\indp}{\mathbf1_{\PP}}

\newcommand{\st}{\mathop{\sum}\nolimits^{*}}

\newcommand{\lplus}{\log^+}

\newcommand{\Ex}{\mathbb E}

\newcommand{\Mup}{M_+}
\newcommand{\Mlo}{M_-}
\begin{document}
\begin{center}
{\LARGE\bfseries Prime counts just beyond the square root\\[3pt]
and a cubic bound for the mean absolute error\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Fix a nonzero integer $a$. How fast can the error in the
prime number theorem for the class $a\bmod q$ grow, on average,
as the moduli cross the square root of the counting range?
Put $w=(\log\log X+\max(0,\log(Q/\sqrt X)))/\log X$.
We prove
\[
  \sum_{\substack{Q<q\le 2Q\\(q,a)=1}}
   \left|\pi(X;q,a)-\frac{\pi(X)}{\varphi(q)}\right|
       \ll_a \pi(X) w^3
           \qquad(1\le Q\le X^{0.5001}).
\]
In particular the sum over all moduli up to
$\sqrt X\exp(o((\log X)^{3/4}))$ is $o(\pi(X))$.

A nonnegative correction to the prime indicator has relative
mass $O(w^2)$. Its sign comes from counting partitions of at most
six primes. A comparison of a residue class with its lifts to
larger moduli reduces the cost by a further factor $w$.
The same decomposition compares the prime discrepancy with
discrepancies for products of two primes in two explicit ranges.
That comparison holds up to $X^{27/53-\eps}$ and gives explicit
upper and lower bounds for almost all moduli.
\end{abstract}

\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.11em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{How far can one sum the absolute errors?}\label{sec:error}

At $q$ near $\sqrt X$ the expected number of primes up to $X$
in a reduced residue class is still large. We ask how far one
can increase the upper limit on $q$ while keeping the sum of
the absolute errors small compared with the total number of
primes. This comparison charges us for every range of moduli
that we cross.

Fix an integer $a\ne0$. Let $\pi(X;q,a)$ count primes up to
$X$ congruent to $a$ modulo $q$, and write $\pi(X)$ for the
total count. Set
\[
 e_q(X)=\pi(X;q,a)-\frac{\pi(X)}{\varphi(q)},\qquad
 Z_q(X)=\frac{\varphi(q)e_q(X)}{\pi(X)}.
\]
Use $q\sim Q$ for $Q<q\le2Q$ and a star on a sum over moduli
for $(q,a)=1$. All logarithms are natural. Put
\[
         L=\log X,\quad \ell=\log L,\quad
 w=w(X,Q)=\frac{\ell+\lplus(Q/\sqrt X)}{L},
 \qquad \lplus(t)=\max(0,\log t).
\]

\begin{thm}\label{th:mean}
For $X$ sufficiently large and $1\le Q\le X^{0.5001}$ we have
\begin{equation}\label{eq:cubic}
          \st_{q\sim Q}|e_q(X)|\ll_a \pi(X) w^3 .
\end{equation}
More generally, for each fixed real $s\ge1$,
\begin{equation}\label{eq:moments}
       \st_{q\sim Q}\frac{|Z_q(X)|^s}{\varphi(q)}
                   \ll_{a,s} w^{s+2}.
\end{equation}
\end{thm}

The interest of the estimates is their uniformity as
$w\to0$. For fixed $Q=X^{1/2+\delta}$ the right side of
\eqref{eq:cubic} retains a term of order $\pi(X)\delta^3$.
The number $0.5001$ just specifies a neighborhood in which we
give the proof. Any fixed upper exponent less than one is
then possible, with a different constant, by Brun--Titchmarsh.

\begin{cor}\label{cor:sum}
For $0\le U\le 0.0001 L$,
\[
  \st_{q\le\sqrt X\exp U}|e_q(X)|
         \ll_a \pi(X)\frac{(U+\ell)^4}{L^3}.
\]
Thus $U=o(L^{3/4})$ gives a sum $o(\pi(X))$.
\end{cor}

\begin{proof}
Use Bombieri--Vinogradov \cite[Theorem 17.1]{IK} up to
$\sqrt X/L^{B}$ with $B$ a sufficiently large absolute
constant. There are $O(U+\ell)$ remaining dyads. On each,
$w\le(U+\ell)/L$.
\end{proof}

For example, at $Q=\sqrt X(\log X)^{10}$ one dyad costs
$O_a(X\ell^3/L^4)$, and the sum up to $Q$ costs
$O_a(X\ell^4/L^4)$. On a dyad near $Q=X^{1/2}\exp(L^{7/10})$
the cubic bound saves a factor $L^{9/10}$ against $\pi(X)$.
There are $O(L^{7/10})$ dyads above the classical cutoff,
leaving a factor $L^{1/5}$ in the cumulative estimate.

\subsect{Where the three powers come from}
We first add a nonnegative function to the prime indicator
so that the resulting weight has a small discrepancy. The
function counts products in which two large factors have
nearly the same size, as do two smaller factors. Each
constraint costs one power of $w$ in mass. The construction
also produces terms of both signs. The pointwise sign of
their sum is a separate combinatorial fact.

Next we prove a distribution estimate for these products on
moduli with a prime divisor of intermediate size. The
complement has mass $O(w)$ under the measure $1/\varphi(q)$.
We need the majorant only there. Finally a signed estimate
for the primes transfers the resulting bound on the positive
errors to the absolute errors. To estimate higher moments we
also use a minorant, with a larger loss of order $w$.

There is a second use for the same factorization argument.
The only products that require the extra work near the
square root can be identified in several different
convolution expansions. Comparing their coefficients gives
a test for a fixed positive increase in the exponent of
distribution.

\section{Two ranges of products of primes}\label{sec:products}

On $x<n\le y\le 2x$ write $P=\indp$ for the prime indicator
and $*$ for Dirichlet convolution, counting ordered
factorizations. Define
\[
 D_q(f)=\sum_{x<n\le y} f(n)
          \left(\ind_{n\equiv a\bmod q}
                -\frac{\ind_{(n,q)=1}}{\varphi(q)}\right).
\]
Fix $0<\eps<\delta\le1/106$. In this section $f\simeq g$ means
that for each $A>0$, uniformly in $y$,
\begin{equation}\label{eq:relation}
 \st_{q\le x^{1/2+\delta-\eps}}
       |D_q(f)-D_q(g)|\ll_{a,\delta,\eps,A} x(\log x)^{-A}.
\end{equation}
The subtraction is inside the absolute value. Let
\begin{equation}\label{eq:CI}
 C=[x^{1/2-\delta},x^{1/2+\delta}],\qquad
 I=[x^{1/4-3\delta/2},x^{1/4+3\delta/2}],\qquad
 P_C=\ind_C P,\quad P_I=\ind_I P .
\end{equation}

\begin{thm}\label{th:pairs}
With no restriction on the factorization of the moduli,
\begin{equation}\label{eq:pairs}
     8P+12(P_C*P_C)-3(P_I*P)\simeq0.
\end{equation}
There is also a single symmetric test. Put
\begin{equation}\label{eq:W}
 W(m)=\ind_C(m)\sum_{\substack{p p'=m\\|\log_x(p/p')|\le2\delta}}1,
 \qquad G=P_C+\frac{1-\sqrt{2/3}}2 W,
\end{equation}
where $p,p'$ are prime and $\log_x t=(\log t)/\log x$. Then
$0\le G\le1$ and
\begin{equation}\label{eq:G}
                     P+\tfrac32 G*G\simeq0.
\end{equation}
\end{thm}

In particular $P\simeq0$ is equivalent to
$4(P_C*P_C)\simeq P_I*P$, and also to $G*G\simeq0$.
Proving distribution separately for the two semiprime
ranges would suffice. These are still open steps in the
argument. For $\delta=1/106$ the upper exponent in
\eqref{eq:relation} is $27/53-\eps$. The same implication
passes to $n\le X$ by using half the exponent margin on
dyads $x\ge X/(\log X)^B$ and a trivial bound below.

\subsect{An example that determines the coefficients}
Suppose four factors have exponents
$(0.31,0.31,0.19,0.19)$ to base $x$. There are four pairs
whose product and complementary product both belong to $C$.
With four quarters there are six such pairs. Call their
number $c$ and the number of exponents in the interval
defining $I$ by $i$. In the two examples $(c,i)=(4,0)$ and
$(6,4)$ respectively. In either case
\[
              8\left(-\frac14\right)
             +12\frac{c}{24}-3\frac{i}{12}=0.
\]
These fractions will be the coefficients of the same
ordered product in three expansions. The analytic issue
is to show that only these two possibilities at rank four,
and two more at higher ranks, need to be compared.

\begin{thm}\label{th:envelopes}
For fixed $\delta,\eps$ as above there are real weights
$\rho_-\le P\le\rho_+$ on $n\le X$, independent of $q,a$,
such that for each $A>0$ and either sign
\begin{equation}\label{eq:weight}
 \st_{q\le X^{1/2+\delta-\eps}}
 \left|\sum_{n\le X}\rho_\pm(n)
       \left(\ind_{n\equiv a\bmod q}
                    -\frac{\ind_{(n,q)=1}}{\varphi(q)}\right)\right|
           \ll_{a,A,\eps,\delta} X L^{-A}.
\end{equation}
Their masses divided by $\pi(X)$ tend respectively to
$1-V(\delta)$ and $1+U(\delta)$, where as $\delta\to0^+$
\begin{align}
  U(\delta)&=(44+96\log(3/2))\delta^2+O(\delta^3),\label{eq:U}\\
  V(\delta)&=12\log(3/2)\delta+O(\delta^2).\label{eq:V}
\end{align}
For $1\le Q\le X^{1/2+\delta-\eps}$, outside
$O_{a,A,\eps,\delta}(Q L^{-A})$ moduli $q\sim Q$ coprime
to $a$, we have
\begin{equation}\label{eq:bounds}
       1-V(\delta)-o(1)\le 1+Z_q(X)\le1+U(\delta)+o(1).
\end{equation}
\end{thm}

For instance, for almost all moduli in a dyad starting at
$X^{0.501}$ one has
\[
             0.99487<\frac{\varphi(q)\pi(X;q,a)}{\pi(X)}
                         <1.000086.
\]
At $X^{0.509}$ the corresponding bounds are $0.93347$
and $1.00992$. Section~\ref{sec:constants} gives the
one-sided numerical estimates, including the small
change of parameter needed here. The functions in
\eqref{eq:U}--\eqref{eq:V} are defined by first fixing
$\delta$ and letting $X$ tend to infinity. We will use
separate uniform estimates to prove Theorem~\ref{th:mean}.

\section{Previous estimates and the proof}\label{sec:comparison}

The work of Bombieri, Friedlander and Iwaniec
\cite{BFI,BFII,BFIII} is a starting point for estimates of
this kind. For $Q=X^{1/2+\delta}$ the estimate recorded as
Theorem~A in Maynard \cite[Section 1.1]{MayI} from
\cite{BFII,BFIII} has right side
\[
           \ll_a \delta^2\frac{X}{L}+
                    \frac{X\ell^{O(1)}}{L^3}.
\]
Maynard also points out there that his methods should, for
example, give a version with $\delta^4$ in place of
$\delta^2$. Our aim here is to give a proof with a uniform
cubic bound for the whole expression, including the region
where $Q/\sqrt X$ is bounded by a power of $\log X$. Near
this endpoint an estimate requiring a fixed power gap
between two lengths does not give the needed uniformity.

The two pairs of nearly equal factors already occur
as the boundary configuration $B_4$ of
\cite[pp.~389--390]{BFII}, alongside $B_5$ and $B_6$.
We keep track of which subsets and complements are both
close to the square root. This gives the identities of
Section~\ref{sec:products} and a pointwise sign after
combining different numbers of factors. We use the resulting majorant
only on moduli without a suitable prime divisor. Their
relative scarcity gives the third power in the mean bound.

\subsect{A divisor of the modulus}
Maynard's Theorem~1.1 gives arbitrary logarithmic savings
with absolute values for moduli $q=q_1q_2$ with a divisor in
a suitable range. For example, with $Q=X^{1/2+\delta}$ and
$\delta>0$ small and fixed, one may take $q_1$ of size
$X^\nu$ with $2\delta<\nu<1/10-7\delta/5$. The first two
conditions of that theorem reduce, up to margins, to
$2\delta<\nu$ and $7(1/2+\delta)+5\nu<4$. The third
condition is then automatic for small $\delta$.
For more general multilinear weights see Li \cite{LiMulti}.
Here a prime divisor as small as
$(Q^2/X)(\log X)^B$ when $Q\ge\sqrt X$ is important.
We prove a comparison for a single complementary modulus
in Section~\ref{sec:lifts}. It permits arbitrary bounded
coefficients and arbitrary lifts of one common residue
class.

\subsect{Weights for the prime indicator}
Li \cite[Section 2]{LiH} distinguishes the masses of
well-distributed upper and lower weights from bounds on the
actual prime count for almost all moduli. For the latter,
Tables~2.2 and~2.7 there give $1.0001$ and $0.8636$ at
exponent $0.501$. Our values are given after
Theorem~\ref{th:envelopes}. At $0.502$ Li's upper bound
$1.0003$ for almost all moduli is smaller than the one in
Section~\ref{sec:constants}. For the mass of a well-distributed
majorant the corresponding entry in Li's Table~2.1 is
$1.5977$. The distinction matters for the argument leading
to \eqref{eq:cubic}, which uses a majorant with an
arbitrary logarithmic saving in its discrepancy.

\subsect{Organization}
Section~\ref{sec:shortgap} explains how the logarithmic
gap in \cite[Theorem 3]{BFII} applies to a product of
two lengths just above the modulus. Sections~\ref{sec:boxes}
and~\ref{sec:intervals} give the other analytic estimates.
We classify the remaining ordered products in
Section~\ref{sec:selection}. Section~\ref{sec:counts} proves
Theorem~\ref{th:pairs} and Section~\ref{sec:signs} establishes
the signs of the two corrections. We prove
Theorem~\ref{th:mean} in Section~\ref{sec:cubic} and
Theorem~\ref{th:envelopes} in Sections~\ref{sec:mass}
and~\ref{sec:constants}. Section~\ref{sec:closest} computes
a leading coefficient in the cubic bound for the limit
at fixed exponent. Our estimates use Siegel--Walfisz
and the implied constants need not be effective.

\section{Lifting one residue class}\label{sec:lifts}

For this section let $x=MN$, with
$x^{0.48}\le M,N\le x^{0.52}$. Let $\beta_m,\alpha_n$
be complex coefficients of modulus at most one on
$m\sim M,n\sim N$. Write
\[
 A(q,c)=\sum_{m,n}\beta_m\alpha_n\ind_{mn\equiv c\bmod q},
 \qquad
 \Delta(q,c)=A(q,c)-\frac1{\varphi(q)}
                  \sum_{(mn,q)=1}\beta_m\alpha_n .
\]
Knowing $A(d,b)$, we expect a share about $1/p$ of it at
each lift to modulus $dp$. The following estimate measures
the error of this prediction even when the lift is selected
separately for each prime.

\begin{prop}\label{prop:lifts}
Fix one integer $x^{0.46}\le d\le\min(M,N)$ and one reduced
residue class $b$ modulo $d$. For $2\le R\le x^{0.015}$ and
an absolute constant $C_0$,
\begin{align}
 &\sum_{\substack{p\sim R\\ p\ \mathrm{prime}\\p\nmid d}}
   \max_{\substack{c\bmod dp,\ (c,dp)=1\\c\equiv b\bmod d}}
      \left| A(dp,c)-\frac{A(d,b)}p\right| \notag\\
 &\hspace{22mm}\ll \frac xd (\log x)^{C_0}
       \left(R^{-1/2}+(d/N)^{1/2}+(d/M)^{1/4}\right).
                                                       \label{eq:lifts}
\end{align}
The same holds for $\Delta$ in place of $A$.
The coefficients may depend on $d,b$.
\end{prop}

The condition that all lifts agree modulo $d$ is used in
both applications of Cauchy's inequality below. The proof
is related to the estimates of Zhang \cite{Zhang} and to
\cite[Section 17]{MayI}. We take advantage of the small size
of $R$ to keep $d$ fixed throughout.

\begin{proof}
It suffices to treat $A$. Indeed, $(d,p)=1$ gives
$\varphi(dp)=(p-1)\varphi(d)$, and $O(x/p)$ pairs have
$p\mid mn$. Since $d/\varphi(d)\ll\log\log(3d)$, the
extra cost for $\Delta$ is $O(x\log\log(3d)/(dR))$.

\subsect{The first square}
Choose maximizing lifts $c_p$ and complex $u_p$ of modulus
at most one removing the absolute values. All our sums
over $p$ have the restrictions in \eqref{eq:lifts}.
In $A(d,b)/p$ we may insert $p\nmid n$ at a total cost
$O(x/(dR))$, by counting $O(N/p)$ multiples and $O(M/d)$
choices of $m$ per multiple. Put
\[
 F_p(m)=
 \sum_{\substack{n\sim N,\ p\nmid n\\mn\equiv b\bmod d}}
   \alpha_n\left(\ind_{mn\equiv c_p\bmod p}-\frac1p\right).
\]
Choose a nonnegative smooth $\psi$, supported on $[1/2,5/2]$,
equal to one on $[1,2]$, with
$\widehat\psi(t)\ll \exp(-c_0\sqrt{|t|})$ for some $c_0>0$.
One can square the cutoff of \cite[Section 6]{MayI} and
integrate by parts $\asymp\sqrt{|t|}$ times, with a small
constant. Use $e(t)=\exp(2\pi i t)$,
$e_q(t)=e(t/q)$, and the Fourier transform with phase
$e(-tu)$. By Cauchy's inequality,
\[
 \left|\sum_m\beta_m\sum_pu_p F_p(m)\right|^2
       \ll M\sum_m\psi(m/M)\left|\sum_p u_p F_p(m)\right|^2 .
\]
Compare the last sum with $T=MN^2/d^2$, so that
$\sqrt{MT}=x/d$.

On the diagonal $p_1=p_2$, bound the two parts of $F_p$
separately. The constant term costs $O(T/R)$. For the
congruence, each $m$ leaves at most $1+N/(dp)$ choices of
$n$. The total number of pairs for one prime in the support
is $\ll (x/(dp))(\log x)^{O(1)}$, by Shiu's theorem
\cite[Theorem 1]{Shiu} applied to the divisor function on $[x/2,5x]$
in the reduced class $c_p$ modulo $dp\le2x^{0.515}$.
Both exponents in Shiu's theorem may be taken as $1/4$.
Consequently the diagonal divided by $T$ is
\begin{equation}\label{eq:diag}
             \ll (\log x)^{O(1)}(R^{-1}+d/N).
\end{equation}
The same estimate from Shiu, together with $|A(d,b)|\ll x/d$,
proves \eqref{eq:lifts} trivially if $d/M>(\log x)^{-5}$.
Assume henceforth that $d/M\le(\log x)^{-5}$.

\subsect{The zero frequency}
For $p_1\ne p_2$ the two congruences modulo $d$ force
$n_1\equiv n_2\bmod d$, $(n_1,d)=1$. Keep $p_i\nmid n_i$.
Expand the two differences. For $J\subseteq\{1,2\}$ retain
the congruence at $p_i$ when $i\in J$, and take the constant
otherwise. Set $D=\prod_{i\in J}p_i$ and $j=|J|$.
For fixed $n_i,p_i$, the sum over $m$ is now on one class
modulo $dD$. By Poisson summation its value, including the
constants and sign, is
\begin{equation}\label{eq:poisson}
 \frac{(-1)^{2-j}M}{dp_1p_2}
 \sum_{h\in\Z}\wh\psi\left(\frac{hM}{dD}\right)
 e_d(hb\ov{Dn_1})
 \prod_{i\in J} e_{p_i}(h c_{p_i}\ov{n_i d(D/p_i)}).
\end{equation}
Bars in exponential arguments denote inverses in the
indicated modulus. The zero frequencies cancel exactly.
For each $J$ keep $0<|h|\le H_j=2^j d R^j(\log x)^4/M$.
The omitted terms cost less than any negative power of
$x$ after all summations. Thus $H_0<1$, and $H_j\le 2^j R^j$.

\subsect{The second square}
Fix $j=1$ or $2$ and the corresponding set $J$. Denote the
product of the exponential factors in \eqref{eq:poisson} by
$\mathcal X(n_1,n_2)$. Extract $M/(dR^2)$ and absorb the
remaining factors independent of $n_i$ in coefficients
$|v_{p_1,p_2,h}|\ll1$. Apply Cauchy over the $O(N^2/d)$
pairs $n_1,n_2$ to remove $\alpha_{n_1}\ov{\alpha_{n_2}}$.
The contribution divided by $T$ is at most a constant times
the square root of
\begin{equation}\label{eq:lift-square}
  \frac{d}{N^2 R^4}
    \sum_{\substack{n_1,n_2\sim N\\n_1\equiv n_2\bmod d\\(n_1,d)=1}}
      \left|\sum_{\substack{p_1\ne p_2,\ p_i\nmid n_i\\0<|h|\le H_j}}
                   v_{p_1,p_2,h}\,\mathcal X(n_1,n_2)\right|^2.
\end{equation}
In the expansion of this square, use primes on the symbols
for the second copy. If $hD'=h'D$, the number of pairs of
terms is
\[
   \ll R^{4-2j}\frac{H_j}{R^j}\sum_{D,D'\asymp R^j}(D,D')
              \ll R^{4-j} H_j\log(2R).
\]
In fact each product has at most two orderings, each free
prime has $O(R)$ choices, and the number of pairs of
frequencies is $\ll H_j(D,D')/R^j$. The gcd sum follows by
summing common divisors. This costs $O((d/M)(\log x)^5)$ in
\eqref{eq:lift-square}.

Otherwise $w_0=hD'-h'D\ne0$, $|w_0|\ll R^{2j}$. Set
$n_2=n_1+td$ and fix $t$. Separate $n_1$ into classes modulo
the product of all distinct primes of the two copies. This
uses at most $16R^4$ classes and freezes the restrictions
and the phases at those primes. On one such class the
remaining phase is
\[
                        e_d(bw_0\ov{DD'n_1}).
\]
Detect the class additively, with total absolute coefficient
one. On an interval of length at most $d$, every real
modulation of the interval has normalized discrete Fourier
coefficients of $\ell^1$ norm $O(\log(2d))$ modulo $d$,
by summing a geometric progression. Completing the sum
and using the Weil bound for Kloosterman sums
\cite[Corollary 11.12]{IK} therefore costs
\[
          \ll x^{o(1)}(1+N/d)\sqrt{d(d,w_0)}
\]
on the whole interval for this class, since $(bDD',d)=1$.
Sum over the classes, $O(N/d)$ choices of $t$, and
$O(R^4 H_j^2)$ pairs of terms. The cost in
\eqref{eq:lift-square} is
\[
   \ll x^{o(1)} H_j^2 R^{4+j} d^{-1/2}
      \ll x^{10\cdot0.015-0.46/2+o(1)}=x^{-0.08+o(1)}.
\]
Take the square root, add \eqref{eq:diag}, and take the
first square root. The resulting $x^{-0.02+o(1)}$ is absorbed
by $R^{-1/2}$.
\end{proof}

\section{A logarithmic gap above the modulus}\label{sec:shortgap}

Among several factors we will select two whose product
is larger than the modulus. Even when the ratio is only
logarithmic we can use a theorem of Bombieri, Friedlander
and Iwaniec. The normalization of its small-modulus
assumption matters on sparse sets.

Write $z_0=x^{1/(\log\log x)^3}$. For a sequence $\alpha$
on $n\sim N$ the Siegel--Walfisz condition used here is that
for every $A>0$, all $d,q\ge1$ and $(b,q)=1$,
\begin{equation}\label{eq:sw}
 \sum_{\substack{n\sim N,\ (n,d)=1\\n\equiv b\bmod q}}\alpha_n
   -\frac1{\varphi(q)}
          \sum_{\substack{n\sim N\\(n,dq)=1}}\alpha_n
    \ll_A N\tau(d)^{C_1}(\log N)^{-A},
\end{equation}
with fixed $C_1$. Here $\tau$ is the divisor function.
A divisor bound means a fixed constant times a fixed power
of $\tau$. Constants in estimates may depend on fixed
divisor bounds, the constants in \eqref{eq:sw} and fixed
comparability constants.

\begin{lem}\label{lem:gap}
Let $J\ge K\ge x^{0.15}$, $KJM\asymp x$ and
\[
  \sqrt x(\log x)^{-B}\le Q,\qquad
               Q(\log x)^C\le KJ\le x^{0.545}.
\]
Suppose $\eta_k,\lambda_j,\beta_m$ on
$k\sim K,j\sim J,m\sim M$ have divisor bounds and are
supported on integers with all prime factors exceeding
$x^{0.01}$. Assume \eqref{eq:sw} for $\lambda$.
For $A,B>0$ and $C$ sufficiently large,
\begin{equation}\label{eq:gap}
 \st_{q\sim Q}
   \left|\sum_{k,j,m}\eta_k\lambda_j\beta_m
       \left(\ind_{kjm\equiv a\bmod q}-
                      \frac{\ind_{(kjm,q)=1}}{\varphi(q)}\right)\right|
    \ll_{a,A,B} x(\log x)^{-A}.
\end{equation}
\end{lem}

\begin{proof}
Use \cite[Theorem 3, p.~384]{BFII}, with their $K,L$
equal to $K,J$ respectively and total scale $KJM$.
One can increase each dyadic scale by an arbitrarily
small amount to use their opposite endpoint convention
for the same integers. Their (11.1) is precisely a
logarithmic gap. For (11.2) and (11.3) we have
\[
  K^2J^3=(KJ)^3/K\le x^{1.485},\qquad
  K^4J^2(K+J)\le2(KJ)^3K\le2x^{1.9075}.
\]
The exponents are strictly below $3/2$ and $2$,
respectively. The divisor bounds and support imply
their conditions (A$_2$) and (A$_3$) on p.~371.

In (A$_1$) on p.~364 they require $\sqrt J\|\lambda\|_2$
in place of $J$ in \eqref{eq:sw}. Fix $T$ large in terms
of $A$ and the divisor bounds. For
$\|\lambda\|_2\ge\sqrt J(\log x)^{-T}$ use \eqref{eq:sw}
with an extra $T$ powers of the logarithm.
Otherwise bound \eqref{eq:gap} by
\[
  \sum_{k,j,m}|\lambda_j|\,|\eta_k\beta_m|
       \left(\tau(|kjm-a|)+\sum_{q\le2Q}\frac1{\varphi(q)}\right).
\]
Cauchy's inequality gives a first factor
$\ll\sqrt{KM}\|\lambda\|_2$ and a second factor
$\ll\sqrt x(\log x)^{O(1)}$, by fixed divisor moments
at $n=kjm$ and $n-a$. Indeed the number of triples for
a given $n$ has a divisor bound, and another Cauchy
inequality separates the two arguments. This suffices
for large $T$.
\end{proof}

\section{Products with a lower bound on prime factors}\label{sec:boxes}

We use two sets of parameters. In either case $x<n\le y\le 2x$,
and $C,I,W$ are given by \eqref{eq:CI} and \eqref{eq:W}.
Write $L_x=\log x$ and $\ell_x=\log L_x$.

\begin{enumerate}
\item In the \emph{fixed range} take $0<\eps<\delta\le1/106$,
\begin{equation}\label{eq:fixed}
       \alpha=\frac16-\frac43\delta,\qquad
       \rho=\frac47-\delta^2,\qquad Q\le x^{1/2+\delta-\eps}.
\end{equation}
Use $\simeq$ as in \eqref{eq:relation}.
\item In the \emph{varying range} take
\begin{align}
 &\sqrt x L_x^{-B_0}\le Q\le x^{0.50015},\qquad
  v=\lplus(Q/\sqrt x),\quad h=v+B_2\ell_x,\quad \delta=h/L_x,
                                                       \label{eq:range}\\
 &\alpha=0.16,\qquad \rho=0.57130. \notag
\end{align}
Here $B_0>0$ is fixed. For any requested order of saving $A$,
choose $B_2$ sufficiently large. In this case $\simeq$ refers
to the sum over $q\sim Q$ alone, with error $O(xL_x^{-A})$.
The implied constant may depend on $a,A,B_0,B_2$.
\end{enumerate}
In both ranges a negligible discrepancy is denoted by
$f\simeq0$. The variable $y$ is common to the moduli. All
uses of the notation in the varying range can be made
simultaneously for a fixed finite list of estimates by taking
$B_2$ sufficiently large. In particular $\delta\le0.0002$
in \eqref{eq:range} for large $x$.

\subsect{Why use rough factors?}
A product of $r$ large primes is difficult to estimate
directly. Instead we use factors all of whose primes are
large, without specifying the number of primes in a factor.
Let $P^-(n)$ denote the least prime factor, with $P^-(1)=\infty$.
Set
\[
  z=x^\alpha,\qquad
  H(n)=\ind_{n>1}\ind_{P^-(n)>z},\qquad
  \mathcal L=\sum_{r=1}^6\frac{(-1)^{r-1}}r H^{*r}.
\]
In both ranges $\alpha\ge49/318$ and $z^7>2x$ for large $x$.
On $n\le2x$ this is the convolution logarithm of
$\ind_{\{1\}}+H$. Taking the logarithm of its Euler product,
or just expanding each formal geometric series, shows
\begin{equation}\label{eq:log}
  \mathcal L(n)=
  \begin{cases}
    1/j & n=p^j,\quad p>z,\quad j\ge1,\\
    0 & \text{otherwise}.
  \end{cases}
\end{equation}
We also have $H\ind_I=P_I$ since $\max I<z^2$.
We may discard any terms supported on multiples of a
square $p^2$, $p>z$, at cost $x^{1-\alpha+o(1)}$ for
divisor-bounded coefficients. Indeed there are $O(x/z)$
such integers in the range and each $n$ costs at most
$\tau(|n-a|)+\sum_{q\le x}1/\varphi(q)=x^{o(1)}$.
Here $n\ne a$ for large $x$. This justifies replacing primes
by \eqref{eq:log} on intervals above $z$, including in
convolutions of bounded order.

\subsect{Boundaries}
We will use products of at most six factors of $H$, subject
to a fixed number of inequalities on monomials in the factors,
with fixed exponents and variable thresholds. This includes
products and ratios of subcollections, ordering conditions
and the restriction on the full product. Divide each
coordinate into dyads and then intervals of ratio
$1+L_x^{-D}$. Use dyads starting at $z$ for the factors of $H$.
There are $L_x^{O_D(1)}$ boxes. A boundary involves at most
$O(xL_x^{-D+O(1)})$ tuples in total. Indeed, on fixing the
other variables, some variable with nonzero exponent is in
a relative interval of length $O(L_x^{-D})$, and each
variable has polynomial scale. This also applies to strict
or non-strict inequalities. With $T$ discarded tuples of
product $w\asymp x$ and divisor-bounded multiplicity their
total cost is
\begin{equation}\label{eq:boundary}
 \ll\sum_{\rm tuples}\left(\tau(|w-a|)
                    +\sum_{q\le x}\frac1{\varphi(q)}\right)
 \ll \sqrt{xT}\,L_x^{O(1)},
\end{equation}
by Cauchy and fixed divisor moments. A fixed divisor bound
on the summand merely changes the constant exponent here.
We take $D$ large first and require larger savings on
each retained box. All the upper bounds on the number of
boxes are independent of $B_2$.

\subsect{Small moduli and the auxiliary integer}
Any group of factors of $H$ in such a box gives a convolution
of bounded multiplicity, since there are at most six prime
factors in a total product $\asymp x$. The group satisfies
\eqref{eq:sw} on each covering dyad. Indeed, isolate one
coordinate $w=pv$ with $p=P^-(w)>z$, $p\le P^-(v)$.
Fixing $v$ and the other coordinates leaves an interval
of primes. For $q$ up to any fixed power of $L_x$ use
Siegel--Walfisz for primes \cite[Corollary 5.29]{IK}, subtracting
the primes dividing $d$ at a cost of at most $\omega(d)$,
the number of distinct prime factors of $d$. Cofactors not
coprime to $dq$ give zero on both sides. The cofactor has
size $O(N/z)$ when the group has scale $N$, with bounded
multiplicity. Summing the prime estimates loses at most
a power of $L_x$ and the term $\omega(d)$ has a power
saving in $x$. For larger $q$ use bounded multiplicity
and $1/\varphi(q)\ll q^{-1/2}$. The same proof works for
prime intervals and for any subinterval of the group dyad.

For $q\le\sqrt x L_x^{-B}$, with $B$ sufficiently large for
the desired saving, use Bombieri--Vinogradov on $P$ and
the multiplicative large sieve on products grouped into
two nonempty blocks. To recall the estimate, let $M,N$
be the two scales with $MN\asymp x$, both at least $x^\xi$
for some fixed $\xi>0$. Expand the discrepancy in
nonprincipal characters, write $q=fj$ with $f$ the primitive
conductor and restrict $f\sim U$. For fixed $j$, insert
coprimality to $j$ in both sums. Cauchy and the multiplicative
large sieve \cite[Theorem 7.13]{IK} followed by summation
with $1/\varphi(fj)\ll L_x/(Uj)$ give
\begin{equation}\label{eq:sieve}
 \ll L_x^{O(1)}
       \left(x/U+\sqrt x\,U+\sqrt{xM}+\sqrt{xN}\right).
\end{equation}
Use this for $U$ above a large power of $L_x$ and choose
$B$ afterwards. For smaller conductors sum
\eqref{eq:sw} against the primitive character with $d=j$.
The divisor losses in $j$ cost powers of $L_x$ after
summation with $1/j$.
This also covers a single factor $H$ of total scale
$x$: split off primes and on the composites write
$w=pv$ as above with $v>1$, both variables of polynomial
scale. Separate $p\le P^-(v)$ by a grid in $p$, as below.

\subsect{Lowering the sifting limit}
We may therefore suppose $Q\ge\tfrac12\sqrt x L_x^{-B}$.
For a box as above, one can replace any selected $H$
coordinate by $\ind_{P^-\ge z_0}$ at negligible discrepancy.
Take differences one at a time. The difference in a
coordinate $w$ has the unique representation
\[
     w=pv,\qquad z_0\le p\le z,\qquad p\le P^-(v),
                   \quad p\ \text{prime}.
\]
On a dyad $p\sim N$ separate $pv$ in its interval and
$p\le P^-(v)$ by a grid in $p$ alone of ratio $1+L_x^{-D'}$.
For fixed $v$ and the other variables the affected endpoints
cost $O(N L_x^{-D'}+1)$ possible integers. The scale of $v$
is at most a constant times that of $w$ divided by $N$.
As $N\gg z_0$, the total cost is negligible by
\eqref{eq:boundary} with $D'$ large. After separation combine
$v$ and all remaining coordinates into one divisor-bounded
coefficient on a bounded number of dyads. The short prime
interval satisfies \eqref{eq:sw} with reference scale $N$.

In the varying range use \cite[Proposition 8.1(iii), (57)]{FRunbalanced}.
Indeed $0.16<101/630$, $0.5002<53/105$ and
$z_0>\exp(\sqrt{\log x})$.
In the fixed range let $\nu=\log_x N$.
For $\nu\le 2\delta$ apply \cite[Corollary 1.4]{PascadiFractions}.
The available exponent before its arbitrarily small loss is
at least
\[
         (207-936\delta)/389\ge 1/2+\delta
                \quad\text{for }\delta\le1/106.
\]
For a rectangle of scales $M,N$ cover $(MN,4MN]$ by two
successive product ranges of ratio two in that corollary.
For $2\delta<\nu\le\alpha$ use Fouvry
\cite[Th\'eor\`eme 1]{Fou84} in the form given in the proof
of \cite[Proposition 8.1(iii), p.~25]{FRunbalanced}. We have
\[
       \min\left(\frac{1+\nu}2,\frac58-\frac34\nu\right)
                                      \ge\frac12+\delta .
\]
The lower polynomial bound on $N$ in this second application
follows from $\nu>2\delta$. Choose all fixed losses smaller
than $\eps/100$. Changes in scale by bounded factors are
absorbed by the margins. The residue $a$ is fixed. This
proves the substitution, which will be used only when
the new rough indicator is needed.

\subsect{Two bounded sequences and compatible residue classes}
We record the averaged consequence of
Proposition~\ref{prop:lifts} that we will need. The two sequences must now be fixed
across the moduli. This allows us to apply \eqref{eq:sieve}.

\begin{cor}\label{cor:compatible}
Use the notation and sizes $x=MN$, $M,N,\alpha_n,\beta_m$
of Section~\ref{sec:lifts} and assume \eqref{eq:sw} for
either sequence. Let $\sqrt x L_x^{-B_0}\le Q\le x^{0.51}$,
$T=\min(M,N)$, $Y\ge\max(1,Q/T)L_x^{B}$ and $Z=x^{0.014}$.
For every $A>0$ and sufficiently large $B$ we have
\begin{equation}\label{eq:compatible}
 \sum_d\ \max_{(b,d)=1}
       \sum_{\substack{Y<p\le Z,\ p\ \mathrm{prime}\\p\nmid d,\ dp\sim Q}}
       \ \max_{\substack{c\bmod dp,\ (c,dp)=1\\c\equiv b\bmod d}}
                       |\Delta(dp,c)|\ll_{A,B_0}x L_x^{-A}.
\end{equation}
For $1\le Q\le x^{0.51}$ and any common integer $a$,
\begin{equation}\label{eq:balanced}
 \st_{q\sim Q}|\Delta(q,a)|
       \ll x\frac{\ell_x+\lplus(Q/T)}{L_x}.
\end{equation}
\end{cor}

\begin{proof}
Split the primes into dyads $p\sim R$ starting at $Y$.
For each $d\asymp Q/R$ one has $d\ge x^{0.46}$ and
$d/T\ll L_x^{-B}$. By \eqref{eq:lifts} the replacement of
$\Delta(dp,c)$ by $\Delta(d,b)/p$ costs
$O(xL_x^{C_0+1-B/4})$ in total, uniformly in the chosen
classes. For the latter term sum $1/p$ on each dyad and
apply \eqref{eq:sieve} and the small-conductor estimate
to $d\ll\sqrt x L_x^{-B}$. The maximum in $b$ costs
nothing since the character values at $b$ are bounded by
one. Choose $B$ large after the desired saving.

For \eqref{eq:balanced} we may use the large sieve directly
below $\sqrt x L_x^{-B_0}$ for sufficiently large $B_0$.
Above it take $Y=\max(1,Q/T)L_x^B$ in \eqref{eq:compatible}.
Each remaining modulus either has $p^2\mid q$ for some
$p>Y$ or has no prime divisor in $(Y,Z]$. Their reciprocal
mass is $O(\log Y/L_x)$ by the argument for
\eqref{eq:bad} below, or trivially if $Y\ge Z$.
For any reduced class $c$ we have $|\Delta(q,c)|\ll x/q$.
Indeed, dominate the progression count by the count on
the full pair of intervals without coefficients. This
differs from its coprime mean by $O(q^{1/2+o(1)})$ by
the completion in Lemma~\ref{lem:intervals} below.
That estimate for two plain intervals uses only the Weil
bound. Here $q\le 2x^{0.51}$ and each interval contains
$O(M\varphi(q)/q)$ or $O(N\varphi(q)/q)$ units respectively
by inclusion-exclusion. This proves \eqref{eq:balanced}.
\end{proof}

For $M\asymp N$ the sum in \eqref{eq:balanced} is $o(x)$ on
each dyad $Q=x^{1/2+o(1)}$. This is an absolute scale for
bounded coefficients. On sequences supported on primes,
the much smaller mass of the coefficients matters.

\section{One, two and three interval variables}\label{sec:intervals}

We give details for the composite moduli in the ternary
estimate. The argument follows the rank-three correlation
method of \cite[Section 20]{MayI} and the calculation for
general moduli in \cite[Section 3]{ClaudeI}. Here the
product has no further long coefficient. We use only
the correlation estimate cited below as an input to
the calculation.

\begin{lem}\label{lem:intervals}
A product of one or two factors of $H$ has negligible
discrepancy on every box of Section~\ref{sec:boxes}.
The same holds for three factors if all have scale
$\ll x^{0.41}$.
\end{lem}
\begin{proof}
Lower all sifting limits. Expand each remaining rough
indicator by inclusion-exclusion, retaining only divisors
$d_i\le x^{10^{-6}}$ made of primes less than $z_0$.
For $\gamma=1/\log z_0$ the discarded reciprocal sum
per variable is at most
\[
  \exp(-10^{-6}(\log\log x)^3)
                   \prod_{p\le z_0}(1-p^{\gamma-1})^{-1}.
\]
The product is $(\log x)^{O(1)}$ by Mertens' estimate.
Count multiples and use \eqref{eq:boundary}, with the
extra divisor choices in the multiplicity. For the retained
terms divide the intervals by the $d_i$ and take
$b=a\ov{\prod_i d_i}\bmod q$ when this is defined.
Otherwise both parts of the discrepancy vanish.

The cost for one interval is $O(1+\tau(q)/\varphi(q))$.
For two it is $O(q^{1/2+o(1)})$ by completion and the Weil
bound. Indeed the terms with a zero frequency cancel and
the remaining bound is at most a constant times
\[
       \sum_{1\le h,k\le q}
          \frac{\tau(q)\sqrt q\,(h,k,q)^{1/2}
               +(h,q)(k,q)/\varphi(q)}{hk}
            \ll q^{1/2+o(1)} .
\]
This covers the summations over divisors and moduli.

\subsect{Three intervals}
Write $q=fr$ with $f$ the product of the full prime powers
$p^j\Vert q$ for $j\ge2$, so $r$ is squarefree and
$(r,f)=1$. Discard the moduli with $f>x^{0.001}$ before
expanding the sieve. There are $\ll Qx^{-0.0005}$ of them
in a dyad, by writing a powerful integer as $u^2v^3$ and
summing reciprocals. The divisor bound for the multiplicity
of a product gives a cost $x^{1+o(1)}/Q$ per such modulus.

Order the divided scales as $T_1\le T_2\le T_3$.
We have $T_3\ll x^{0.41}$ and $T_1T_2\ll x^{2/3}$.
For $h\bmod q$ let $G_i(h)$ be the sum of $e_q(-hn)$
on the divided interval. Define
\[
  F_q(\mathbf h;b)=\sum_{\substack{b_1,b_2,b_3\bmod q\\
                      b_1b_2b_3\equiv b\bmod q}}e_q(\mathbf h\cdot\mathbf b),
  \qquad c_q(h)=\sum_{\substack{u\bmod q\\(u,q)=1}} e_q(hu).
\]
In this notation $\Kl_3(t;m)=m^{-1}F_m((1,1,1);t)$.
Finite Fourier inversion gives the discrepancy as
\begin{equation}\label{eq:fourier}
 q^{-3}\sum_{\mathbf h\bmod q}\prod_i G_i(h_i)
            \left(F_q(\mathbf h;b)-\frac{\prod_i c_q(h_i)}{\varphi(q)}\right).
\end{equation}
The bracket vanishes if some $h_i=0$. Otherwise the
Ramanujan part costs $q^{-1+o(1)}$ in total using
$|c_q(h)|\le(h,q)$ and $|G_i(h)|\ll q/|h|$ on least
absolute representatives. Fix signs and dyads
$|h_i|\sim H_i$. Set $B_i=\min(T_i,q/H_i)$, so
$|G_i(h_i)|\ll B_i$, and $\zeta_i=H_iB_i/q$.

For each $p\mid r$ prescribe which $h_i$ vanish modulo
$p$. There are $x^{o(1)}$ patterns. Write $D$ for the
product of the primes with at least one vanishing index,
$d_i'$ for the product attached to index $i$, and $g$
for the product with all three. The local factors with
one, two or three vanishing indices are respectively
$1,-(p-1),(p-1)^2$, by summing the remaining units.
Put $m=r/D$. By the Chinese remainder theorem the part
at $m$ equals $m\Kl_3(b\ov{(fD)^3}h_1h_2h_3;m)$.
By \cite[Lemma 20.1]{MayI} and $|F_f|\le f^2$,
\[
                     |F_q(\mathbf h;b)|\le qfg\,x^{o(1)}.
\]
Counting multiples of $d_i'$ with
$g/\prod_i d_i'\le 1/D$ gives a bound of
$q f D^{-1}x^{o(1)}\prod_i\zeta_i$.
This suffices for $D>x^{0.05}$.

\subsect{Correlation at the remaining squarefree modulus}
Otherwise $m\ge x^{0.4489}$ for sufficiently large $x$.
Put $h_i=g h'_i$, $H'_i=H_i/g$, keeping all divisibility
conditions. The factor $g^3$ in the argument at $m$ is
invertible there. Fix $h_3\bmod f$, so that the part at
$f$ now depends only on $h_1,h_2$. With
$J=H'_1 H'_2$ and $Y=H'_3$, group by $l=|h'_1h'_2|$
and $k=|h'_3|$, putting the fixed local factors divided by
their bounds and the ratios $G_i/B_i$ in the coefficients.
The sum to be bounded has the form
\[
       \sum_{\substack{J<l\le4J,\ k\sim Y\\(lk,m)=1}}
                   A_l C_k \Kl_3(tlk;m)
       \quad\text{with}\quad |A_l|\ll\tau(l),\quad |C_k|\ll1,\quad
          (t,m)=1.
\]
Nonempty ranges have $H'_i\ge1/2$.
If $J<2$, the pointwise bound alone gives the estimate
below since $m^{1/4}/\sqrt J\gg1$. For $J\ge2$,
apply Cauchy in $l$. Keep $(l,m)=1$ in the second factor,
majorize its interval by two nonnegative smooth cutoffs
of scales $J,2J$ and expand the square.
By \cite[Lemma 20.2]{MayI} with $s=m,r_1=r_2=1$
(see \cite[Corollary 6.26]{Polymath}), the square is at most
\[
  J x^{o(1)}
       \left(JY+(1+J/m)\sqrt m
             \sum_{\substack{k,k'\sim Y\\k\ne k'}}(k-k',m)^{1/2}\right)
\]
up to a constant. We used the pointwise bound on the
diagonal. Counting nonzero differences divisible by each
divisor of $m$ bounds the last sum by $Y^2x^{o(1)}$.
Relative to $JY$ the original sum thus costs at most
$x^{o(1)}(Y^{-1/2}+m^{1/4}/\sqrt J+m^{-1/4})$.

Return to \eqref{eq:fourier} and sum over at most $f$
classes. The factor $g$ in the local bound and the three
changes of scale give a net $g^{-2}$. The resulting bound is
\begin{align*}
 &q f^2g^{-2}x^{o(1)}\prod_i\zeta_i
        \left(\sqrt{g/H_3}+\frac{g m^{1/4}}{\sqrt{H_1H_2}}+m^{-1/4}\right)\\
 &\qquad\le q f^2 x^{o(1)}
       \left(\sqrt{T_3/q}+\sqrt{T_1T_2}\,q^{-3/4}+m^{-1/4}\right)
                \ll q x^{-0.038}.
\end{align*}
We used $\zeta_i/\sqrt{H_i}\le\sqrt{T_i/q}$ and
$q\ge x^{1/2-o(1)}$. This argument also covers short
frequency intervals. The total is negligible since
$Q^2 x^{3\cdot10^{-6}-0.038}\le x^{1+2/106+3\cdot10^{-6}-0.038}$.
\end{proof}

\section{Which products remain?}\label{sec:selection}

Call a partition of the ordered factors into two nonempty
parts \emph{central} if the product on each side belongs to
$C$. A central pair is a set of two indices giving such a
partition. The terminology concerns a set and its
complement together. In particular at rank four a single
central partition accounts for two central pairs.

Write the exponents $\log_x n_i$ of the factors in decreasing
order as $A,B,C',D',E,F$, stopping after the available ones.
Their sum $\Sigma$ lies in $[1,1+\log_x2]$. Here and below
statements about these exponents refer to actual tuples.
For the estimates one can select a tuple in each box left
after Section~\ref{sec:boxes}. Its lengths agree with the
reference scales up to constant factors. All inequalities
defining the retained regions may be included in that
initial grid.

\begin{prop}\label{prop:profiles}
In the expansion of a product of at most six factors of
$H$, with any of the monomial restrictions of
Section~\ref{sec:boxes}, all terms outside the following
four regions have negligible discrepancy.
\begin{enumerate}
\item Four factors, all six pairs central. Each factor is in $I$.
\item Four factors, $A+B>\rho$, with the four pairs between
$\{A,B\}$ and $\{C',D'\}$ central.
\item Five factors, the four pairs containing $A$ central.
\item Six factors, all twenty triples central with their
complements.
\end{enumerate}
In the last three regions no factor is in $I$. In all four
regions the stated sets and their complements are the
complete list of central sets.
\end{prop}

\begin{proof}
\subsect{Available tests}
Work above the small-modulus cutoff of
Section~\ref{sec:boxes}, increasing the savings in all
inputs to cover the number of boxes. Let $\omega=\log_x Q$,
so $\omega\le0.50944$ and $\omega\ge1/2-o(1)$.
A partition which is not central has a side with exponent
strictly greater than $1/2+\delta$, since $\Sigma\ge1$.
Suppose we split such a side into two blocks of exponents
$k,l$ and put the rest in a third block. Set $s=k+l$.
The product of the two lengths exceeds $Q$ by a power
in the fixed range and by at least a constant times
$L_x^{B_2}$ in the varying range. We use the following tests.

\begin{enumerate}
\item[(i)] For $s\le\rho$ with $k,l\ge\alpha$ use
\cite[Lemma 8.6]{MayI} after arranging $k\ge l$. We have
$l>s/4$ with a fixed margin, as $49/318>(4/7)/4$,
and $s$ stays below $4/7$ by a fixed amount in each range.
\item[(ii)] When the block of exponent $l$ is a single
factor, lower its sifting limit and use
\cite[Lemma 8.5]{MayI}, from \cite[Theorem 5*, p.~387]{BFII}.
It suffices that $3k-l+\omega$ and $k-l+2\omega$ are at
most $0.997$. We use this only for $s>0.56$.
\item[(iii)] For $k+\omega<0.97$, $s+\omega/7<0.6825$,
$s+3l+\omega<1.78$, use \cite[Proposition 8.3]{MayI}.
Here $0.6825<153/224$ and $1.78<57/32$.
\end{enumerate}
In (i) and (iii), whenever $s\le0.54$, use
Lemma~\ref{lem:gap} instead, with the shorter of the
two blocks first. There is a fixed margin to $0.545$.
All three blocks still consist of the original rough
factors, and each satisfies \eqref{eq:sw} by
Section~\ref{sec:boxes}. Above $0.54$ the gap from
$\omega$ is fixed. In Proposition 8.3 take the exponent
of the logarithmic saving larger also than the exponent
in the small-modulus cutoff, to meet the lower bound on
$Q$. In (ii) the
other two blocks may keep their original coefficients.
All lengths in the three tests have polynomial size.
The correction \cite{BFIcorr} leaves the theorem statements
of \cite{BFI} unchanged.

\subsect{At most three factors}
Use Lemma~\ref{lem:intervals}, except when there are
three factors with $A>0.41$. Then $k=C'\le0.295+o(1)$,
$l=A$ give $s>0.564$, and (ii) applies.

\subsect{Four factors}
First examine $A+D'$ against $B+C'$. Since
$A+D'\ge(1+2D')/3>0.436$, we have $B+C'<0.565$.
If the partition fails, use (i) on the excessive side
up to $\rho$. Above $\rho$ the side must be $A+D'$.
Then $A>(3\rho-\Sigma)/2>0.356$ and $D'<0.215$,
so (ii) applies with $l=A,k=D'$.

We may now assume this first partition central. Then
$C'\le(1/2+\delta)/2<0.255$. Examine $A+C'$ against
$B+D'$. Since $B+D'\le A+D'\le1/2+\delta$, only
the former can exceed $\rho$. If it does,
$A>\rho-0.255>0.316$, and (ii) applies with $l=A,k=C'$.
For an excessive side up to $\rho$ use (i).

We have retained all four mixed pairs. Applying (i) once
more to the partition $A+B$ against $C'+D'$ leaves precisely
the two alternatives stated. If all six pairs are central,
for any exponent $u$ the three sums through it belong
to $[\Sigma-1/2-\delta,1/2+\delta]$ and add up to
$\Sigma+2u$. Since $\Sigma\ge1$, this places $u$ within
$3\delta/2$ of $1/4$. Otherwise
$A-B,C'-D'\le2\delta$, so
\[
  B>\rho/2-\delta,\qquad
  C'\le(1-\rho)/2+\delta+o(1).
\]
These bounds exclude $I$. No singleton is central, since
even $A$ is at most $1/2+\delta-\alpha$.

\subsect{Five factors}
Here $0.4\le A+B\le \Sigma-3\alpha<0.538$.
For any of the four pairs through $A$ which is excessive
use (i). For an excessive complement of $A+B$ take
$k=C'+D',l=E$. Then $s\le0.60+o(1)$, $l\le0.20+o(1)$
and $k\le0.60-\alpha+o(1)<0.447$. Thus (iii) applies.

After retaining this partition, $B<0.255$ and
$C'+D'+E<0.510$. The complement of $A+C'$ has sum at
most $0.255+2(0.510)/3=0.595$. For this complement take
$k=B+D',l=E$, so $k<0.434$ and $l<0.170$.
Use (iii) if the sum is excessive. With both partitions
retained, $C'\le1/2+\delta-2\alpha<0.202$ and
$B\le C'+2\delta<0.221$. For the last two pairs through
$A$ the complementary sum is less than
$0.221+0.510-\alpha<0.577$. Take the two larger exponents
in the complement for $k$ and the remaining one for $l$.
Then $k<0.423$ and $l<0.202$, which again suffice for (iii).

For the surviving terms $E\le(1/2+\delta)/3$,
$A\ge1/3-4\delta/3$ and $B\le E+2\delta<0.190$.
These exclude $I$. No pair of the four smaller factors
is central and $A\le1/2+\delta-\alpha$.

\subsect{Six factors}
Every triple has sum at most $\Sigma-3\alpha<0.538$.
If a partition into triples fails, use (i), grouping two
factors against one in the excessive triple. Otherwise
any two exponents differ by at most $2\delta$, by comparing
triples sharing two indices. They all lie below
$\Sigma/6+2\delta<0.186$. This excludes $I$, singletons
and pairs, proving the proposition.
\end{proof}

\section{Counting central subsets}\label{sec:counts}

Let $T_r(n)$ count ordered factorizations of $n$ into $r$
factors of $H$ retained by Proposition~\ref{prop:profiles},
including both regions when $r=4$. Let $T(n)$ count just
the first region with four factors. Applying the proposition
to \eqref{eq:log} alone gives
\begin{equation}\label{eq:raw}
                    P\simeq -T_4/4+T_5/5-T_6/6 .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:pairs}]
Set $\mathcal L_C=\ind_C\mathcal L$ and $H_I=\ind_I H$.
By Section~\ref{sec:boxes} it suffices for \eqref{eq:pairs}
to consider
\[
           8\mathcal L+12(\mathcal L_C*\mathcal L_C)
                           -3(H_I*\mathcal L).
\]
Average the coefficient on each ordered $r$-tuple over all
permutations before subdividing into boxes. Let $c_j$ count
central sets of $j$ indices and let $i$ count individual
factors in $I$. For $r\ge2$ the coefficient is
\begin{equation}\label{eq:symmetric}
 \frac{8(-1)^{r-1}}r
   +12(-1)^r\sum_{j=1}^{r-1}\frac{c_j}{j(r-j)\binom rj}
   -\frac{3(-1)^{r-2}i}{r(r-1)} .
\end{equation}
Indeed, every set of $j$ indices has the same chance to
occupy the first block, and each individual index has
probability $1/r$ of occurring first. These statements
also hold with repeated factors. On the regions of
Proposition~\ref{prop:profiles} the terms in
\eqref{eq:symmetric} are as follows.
\begin{center}
\begin{tabular}{@{}cclrrr@{}}
\toprule
$r$ & $i$ & Nonzero counts & $8\mathcal L$ &
        $12\mathcal L_C*\mathcal L_C$ & $-3H_I*\mathcal L$\\
\midrule
4 & 4 & $c_2=6$ & $-2$ & $3$ & $-1$\\
4 & 0 & $c_2=4$ & $-2$ & $2$ & $0$\\
5 & 0 & $c_2=c_3=4$ & $8/5$ & $-8/5$ & $0$\\
6 & 0 & $c_3=20$ & $-4/3$ & $4/3$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
Every row sums to zero, proving \eqref{eq:pairs}.

\subsect{A gap between two possible ratios}
Put $g=\rho-1/2-\delta>2\delta$. Consider a central pair.
If all six pairs at rank four are central, the exponents
in it differ by at most $2\delta$, by adding a common
third exponent. In the other region at rank four the pair
is mixed. If it joins $u$ to $v$ with $u>v$, and $u'$ is
the other large exponent, then
\[
                    u-v=(u+u')-(v+u')>g.
\]
At rank five the large exponent is at least
$1/3-4\delta/3>\rho/2$. Any central pair containing it
has exponent difference greater than $g$, since the
sum is at most $1/2+\delta$. There is no central pair
at rank six.

Define
\[
 J_0(m)=\ind_C(m)
       \sum_{\substack{pp'=m\\2\delta<|\log_x(p/p')|\le g}}1.
\]
In both $J_0$ and $W$ the two exponents are between
$(1-\rho)/2>\alpha$ and $\rho/2<2\alpha$. Hence we can
use factors of $H$ in place of primes, with the same
product and ratio constraints. The preceding gap and
Proposition~\ref{prop:profiles} give
\begin{equation}\label{eq:ratios}
 P_C*J_0\simeq0,\qquad P_C*W\simeq-\tfrac12 T,\qquad
 W*W\simeq T,\qquad P_I*P\simeq\tfrac13 T .
\end{equation}
For $P_C*W$, expand $P_C$ using $\mathcal L_C$.
Only the first region of the proposition contributes,
with coefficient $-1/2$ from the product of two factors
of $H$. For $W*W$ that region contributes in every order.
For $P_I*P$ only the same region has an index in $I$,
and the other three factors have coefficient $1/3$.

Substitution into \eqref{eq:pairs} yields
\begin{equation}\label{eq:half}
       P+\tfrac32(P_C*P_C)+\tfrac14(P_C*W)\simeq0.
\end{equation}
For $t=(1-\sqrt{2/3})/2$, we have $t^2-t=-1/12$ and
$G*G\simeq P_C*P_C+(t^2-t)T$. This proves \eqref{eq:G}.
Finally $W\le2$ and $P_C,W$ have disjoint supports, giving
$0\le G\le1$. All these calculations apply in both ranges
of Section~\ref{sec:boxes}.
\end{proof}

\section{The signs of the corrections}\label{sec:signs}

The coefficients in \eqref{eq:raw} alternate. Their sum
at a single integer nevertheless has the sign we need.
For $x<n\le2x$ set
\begin{align}
  \Mup&=\mu^2\left(T_4/4-T_5/5+T_6/6\right),\label{eq:upper}\\
  \Mlo&=\tfrac32P_C*(H_C-P_C-J_0/2-W/6),\quad H_C=\ind_C H .
                                                        \label{eq:lower}
\end{align}
Here $\mu^2$ multiplies the parenthesis pointwise.

\begin{prop}\label{prop:sign}
In both ranges we have
\[
          \Mup\ge0,\qquad \Mlo\ge0,\qquad
          P+\Mup\simeq0,\qquad P-\Mlo\simeq0 .
\]
\end{prop}
\begin{proof}
The first comparison follows from \eqref{eq:raw} and the
square estimate of Section~\ref{sec:boxes}.

\subsect{The upper correction}
Take a squarefree product of at most six primes $>z$.
If $T_5=0$ there is nothing to prove. A partition of the
primes into $r$ nonempty parts counted by $T_r$ yields
$r!$ orders. Thus each eligible partition at ranks four,
five and six contributes respectively $6,-24,120$.

With five primes, the largest prime forms a central pair
with each of the others. Merge two of the four smaller
primes. The merged block and the largest prime now have
the two largest exponents, both at least $2\alpha$
in the fixed range. In the varying range the largest
exponent is at least $1/3-4\delta/3>2\alpha$.
The two others are below $0.190$. The two largest exponents
sum to more than $\rho$, since $4\alpha>\rho$. The four
mixed pairs are central, two directly and the other two
by complementation. This gives six different partitions
at rank four, hence $\Mup\ge 6\cdot6-24=12$.

With six primes, a partition at rank five has a unique
doubleton. It is the largest block, because
$2\alpha>\Sigma-5\alpha$. Call a pair of primes good if
each of the four triples through it gives a central
partition. These are exactly the pairs producing a
rank-five term. Let $b$ be their number.
A good pair and any disjoint pair produce a rank-four
partition into two doubletons and two singletons. Again
the two doubletons are largest and their sum in exponents
exceeds $\rho$. All four mixed pairs of blocks are central
by the good pair and complementation.

If every partition into triples is central, $b=15$ and
we obtain at least $15\cdot6/2=45$ partitions at rank
four. Thus
\[
                \Mup\ge6\cdot45-24\cdot15+120=30.
\]
Otherwise fix a failed partition into triples. Every good
pair joins its two sides. Among the six pairs disjoint
from a given good pair at most four can therefore be good.
There are at least $6b-4b/2=4b$ distinct rank-four
partitions just constructed, since an overcount requires
two good pairs. This gives $\Mup\ge6\cdot4b-24b=0$.

\subsect{The lower correction}
The two primes in $J_0$ are distinct and both orders
occur. Among the remaining composites in $H_C$, those
counted by $W$ lose at most $2/6$ in \eqref{eq:lower}.
Thus $\Mlo\ge0$. Also
\[
                        P_C*H_C\simeq0.
\]
Indeed, replacing $P_C$ by $\mathcal L_C$ would require
a central singleton from $H_C$, which none of the four
regions allows. Together with \eqref{eq:ratios} and
\eqref{eq:half} this gives $P-\Mlo\simeq0$.
\end{proof}

The resulting minorant can be negative at a composite
integer. The majorant and minorant both agree with $P$
on primes, and both are bounded in absolute value by
an absolute constant. The latter follows simply by
counting ordered partitions of at most six primes.

\section{The cubic estimate}\label{sec:cubic}

We work first in the varying range \eqref{eq:range}.
All constants in this section may depend on the fixed
parameters of that range.

\begin{lem}\label{lem:uniform}
For $x<n\le2x$ the two masses satisfy
\[
          \sum_n\Mup(n)\ll\frac{x}{L_x}\delta^2,
           \qquad
          \sum_n\Mlo(n)\ll\frac{x}{L_x}\delta .
\]
\end{lem}
\begin{proof}
On a dyad $n\sim U$ meeting the support of $H$, $U\le 2x$,
we have $\sum_{n\sim U}H(n)\ll U/L_x$. Indeed, fix all
prime factors but the largest, apply the prime counting
upper bound to the last one and use
$\sum_{z<p\le2x}1/p\ll1$ for each of the others.

For $\Mup$ retain only $T_4/4+T_6/6$. At rank four the
two larger logarithms differ by at most $2h$, and so do
the two smaller ones. Since the total logarithm is fixed
up to $O(1)$, there are $O(L_x(h+1)^2)$ choices of dyads.
One can specify the first dyad and the two differences
of dyad indices, leaving $O(1)$ possibilities. At rank
six all logarithms differ by at most $2h$, leaving
$O((h+1)^5)$ choices. The products of the dyadic scales
are $\asymp x$ in both cases. Finally,
$\Mlo\le(3/2)P_C*H_C$ uses only $O(h+1)$ pairs of dyads.
The result follows since $h=\delta L_x\gg1$.
\end{proof}

\subsect{Using the local comparison}
Define
\[
               Y=\exp(v+h)L_x^{B_3},\qquad Z=x^{0.013},
\]
where $B_3$ is a sufficiently large fixed constant. Let
$\mathcal G$ consist of the moduli $q\sim Q$ for which
$p\Vert q$ for some prime $Y<p\le Z$.

\begin{lem}\label{lem:good}
For any prescribed $A>0$, with $B_2$ and then $B_3$
chosen sufficiently large, we have
\begin{align}
  \st_{q\in\mathcal G}|D_q(P)|&\ll_{a,A} xL_x^{-A},\label{eq:good}\\
  \sum_{\substack{q\sim Q\\q\notin\mathcal G}}\frac1{\varphi(q)}
                  &\ll \frac{v+\ell_x}{L_x}.\label{eq:bad}
\end{align}
\end{lem}

\begin{proof}
By \eqref{eq:raw} it suffices for \eqref{eq:good} to treat
the three ordered counts $T_r$. In each retained region
choose one central partition. This is possible on boxes
by including all the centrality tests in the grid of
Section~\ref{sec:boxes}. Group the variables according to
the partition. We have two sequences of bounded multiplicity,
both satisfying \eqref{eq:sw}. Their scales $M,N$ lie in
$[\sqrt x \exp(-h),\sqrt x\exp h]$ up to bounded factors,
and $MN\asymp x$.

Apply Corollary~\ref{cor:compatible} with parameter $MN$,
using the reductions of $a$ for all classes. Bounded
multiplicities can be divided out. Since
$Q/\min(M,N)\ll\exp(v+h)$ we can choose $B_3$ sufficiently
large for \eqref{eq:compatible}, after all losses from
boxes and dyads. We have $Z\le(MN)^{0.014}$ for every box. This
uses only the first assertion of the corollary.
Overcounting a modulus with more than one such $p$ is
harmless in these upper bounds.

For \eqref{eq:bad}, multiples of $p^2$ for some $p>Y$
cost $O(\log\log(3Q)/Y)$ by summing multiples on the
dyad. The remaining moduli have no prime factor in
$(Y,Z]$. Put
\[
         f(q)=\frac q{\varphi(q)}
                 \ind_{p\mid q\ \Rightarrow\ p\notin(Y,Z]} .
\]
This is multiplicative and $f(p^j)\le2$. On using
$\log q=\sum_{p^j\Vert q}j\log p$ and dropping
coprimality after splitting off the full prime power,
\[
 \sum_{q\sim Q} f(q)\log q
 \le\sum_{m\le2Q}f(m)\sum_{p^j\le2Q/m}2j\log p
 \ll Q\sum_{m\le2Q}\frac{f(m)}m
\]
by Chebyshev's bound. The Euler product and Mertens'
estimate give
\[
    \frac1Q\sum_{q\sim Q} f(q)
          \ll\frac1{\log Q}\exp\left(\sum_{p\le2Q}\frac{f(p)}p\right)
          \ll\frac{\log Y}{\log Z}\ll \frac{v+\ell_x}{L_x}.
\]
This proves the lemma.
\end{proof}

\subsect{The signed mean}
We recall the input for transferring a one-sided estimate
to the absolute error. For any fixed $a\ne0$, $A>0$,
\begin{equation}\label{eq:signed}
             \st_{q\le D} e_q(X)\ll_{a,A} X L^{-A}
                     \qquad (1\le D\le X^{0.6}).
\end{equation}
Use the unconditional part of \cite[Theorem 6.2 and the
following remark]{Drap} with $a_1=a,a_2=1$. The remark
permits moduli up to $t^{1-\eta}$, for fixed $\eta>0$,
in the estimate for the von Mangoldt function at $t$.
For clarity, the possible exceptional character there
can be removed at the precision in \eqref{eq:signed}.
If its conductor $f$ exceeds a sufficiently large power
of $L$, its total contribution is
$\ll t L^2/\varphi(f)$, by summing $1/\varphi(q)$ over
multiples of $f$. Otherwise apply Siegel--Walfisz to
the primitive character. Removing prime powers at primes
dividing $q$ from its sum costs $O(L^2)$ per induced
character before division by $\varphi(q)$.

Use partial summation for $X\exp(-\sqrt L)\le t\le X$,
where $D\le t^{3/4}$. Below this interval, summing over
divisors of $|n-a|$ first costs $O_a(tL^2+DL)$ at the
cutoff, with $n=a$ separated. The proper prime powers
in the whole interval cost $O_a(X^{1/2+o(1)}+DL)$ by
the divisor bound. Replacing the coprime prime count
in the mean by $\pi(X)$ costs $O(L^{O(1)})$.
This proves \eqref{eq:signed}.

\begin{proof}[Proof of Theorem~\ref{th:mean}]
For $Q\le\sqrt X L^{-B_0}$ use Bombieri--Vinogradov, with
$B_0$ large enough for $s$. We may multiply a first-moment
bound by a constant depending on $s$ here, since
$|Z_q(X)|\ll 1$ by Brun--Titchmarsh \cite[Theorem 6.6]{IK}.
Otherwise work on dyads $x<n\le2x$ with
$x=X/2^i\ge X L^{-B_1}$, $i\ge1$. The part below the last
dyad costs $O_a(XL^{1-B_1}+Q)$ in the sum of absolute
errors, by the divisor count just used. Choose $B_1$ large.
For all retained dyads \eqref{eq:range} applies with
$\delta\ll w$, and $L_x\asymp L$.

Set $y=2x$. In this range the coprime mean for $P$ is
exactly the full prime count divided by $\varphi(q)$.
For $q\notin\mathcal G$ we have
\[
        D_q(P)_+\le |D_q(P+\Mup)|
                        +\frac1{\varphi(q)}\sum_{x<n\le2x}\Mup(n)
\]
by positivity of $\Mup$, where $t_+=\max(t,0)$.
By Proposition~\ref{prop:sign} and
Lemmas~\ref{lem:uniform} and~\ref{lem:good},
\[
  \st_{q\sim Q}D_q(P)_+
       \ll x L_x^{-A}+\frac{x}{L_x}\delta^2\,\frac{v+\ell_x}{L_x}
       \ll_a \frac{x}{L_x}w^3.
\]
The term on $\mathcal G$ was bounded in absolute value.
We may change $\mathcal G$ from one dyad of integers to the
next. Summing and using $|t|=2t_+-t$ with \eqref{eq:signed}
on the whole dyad of moduli gives \eqref{eq:cubic}.

Finally sum the two comparisons of Proposition~\ref{prop:sign}
over the same dyads of integers. Their errors can have
arbitrarily large fixed logarithmic savings by starting
with large enough $A,B_1$ and then choosing $B_2,B_3$.
By Markov's inequality and Lemma~\ref{lem:uniform}, outside
a set of moduli of mass $\sum 1/\varphi(q)\ll L^{-A'}$
with $A'$ as large as desired, we have
\[
                       -O_{a,s}(w)\le Z_q(X)\le O_{a,s}(w^2).
\]
Indeed, for errors $b_q$ in the two comparisons the mass
where $\varphi(q)|b_q|>\pi(X)w^2$ is at most
$\sum |b_q|/(\pi(X)w^2)$. The upper and lower corrections
have nonnegative values, so their coprime sums are bounded
by their full masses. On this exceptional set use
Brun--Titchmarsh. Elsewhere $|Z_q(X)|^s\ll_{a,s}
w^{s-1}|Z_q(X)|$, giving \eqref{eq:moments}.
\end{proof}

\section{Masses at a fixed exponent}\label{sec:mass}

We now work in the fixed range \eqref{eq:fixed}. We use
$U(\delta)$ and $V(\delta)$ for the limiting masses of
$\Mup$ and $\Mlo$ on $x<n\le2x$, divided by $x/\log x$.

\subsect{Passing to integrals}
The limiting normalized count of ordered products of $k$
primes above $x^\alpha$, with the size constraints in
our formulas, is the integral
\begin{equation}\label{eq:density}
     \int\frac{dt_1\cdots dt_{k-1}}{t_1\cdots t_k},
                   \qquad t_k=1-\sum_{i<k}t_i,
\end{equation}
on the corresponding region in exponents. To see this,
fix the first $k-1$ primes and use the prime number theorem
on the remaining dyadic interval. The constraints on that
last prime hold everywhere or nowhere on the interval
except within $O(1/\log x)$ of finitely many hyperplanes
in the other exponents. Mertens' estimate for the reciprocal
sum of primes gives weak convergence to $dt_i/t_i$ on
the compact ranges here. The boundary hyperplanes have
measure zero after the total product restriction has been
taken out. This also handles the shrinking boundary strips
by first enlarging them to a fixed width. Repeated primes
can be discarded by Section~\ref{sec:boxes}.

Write $h_j(s)$ for the density of one block of $j$ primes.
Use \eqref{eq:density} with sum $s$ instead of one and
divide by $j!$ to forget the ordering inside the block.
Set $h_*=\sum_{j\ge1}h_j$. These densities vanish below
their respective thresholds $j\alpha$. Above threshold,
\[
  h_1(s)=\frac1s,\qquad
  h_2(s)=\frac1s\log\frac{s-\alpha}{\alpha},\qquad
  h_3(s)\le\frac{(s-3\alpha)^2}{12\alpha^3}.
\]
The last bound uses the area of a triangle. Grouping primes
into blocks in \eqref{eq:density} has Jacobian one when
we retain the block sums and all but the last coordinate
in each block, with one sum determined by the others.
Thus $T_r/r$ has limiting normalized mass
\begin{equation}\label{eq:blocks}
   \frac1r\int_{\mathcal R_r}\prod_{i=1}^r h_*(s_i)
                \dd s_1\cdots\dd s_{r-1},\qquad
        s_r=1-\sum_{i<r}s_i,
\end{equation}
where $\mathcal R_r$ includes all orders of the regions
in Proposition~\ref{prop:profiles} of rank $r$.
This defines $U(\delta)$ exactly by the three signs
in \eqref{eq:upper}.

\subsect{Two large and two small factors}
For the second region of rank four use the decreasing
order
\[
           u+r,\ u-r,\ v+t,\ v-t,\qquad v=\tfrac12-u .
\]
Here $r,t\ge0$ are real offsets. The four mixed pairs
are central exactly when $r+t\le\delta$.
Put $a_0=\rho/2$, $b_0=1/2-\alpha$.
The domain is
\begin{equation}\label{eq:triangle}
       a_0<u<b_0,\qquad r,t\ge0,\quad r+t\le\delta,\quad t\le b_0-u.
\end{equation}
Indeed $u-r\ge v+t$ follows already from
$2u>\rho>1/2+\delta$. The two smaller exponents are
below $2\alpha$, the larger ones below $3\alpha$.
There are $24$ orders and the absolute Jacobian on the
first three coordinates is two. The contribution to
$U(\delta)$ is therefore
\begin{equation}\label{eq:mainmass}
       12\iiint_{\eqref{eq:triangle}}
                \frac{h_*(u+r)h_*(u-r)}{v^2-t^2}\dd u\dd r\dd t .
\end{equation}

In the first region of rank four the domain instead has
$1/4+(r+t)/2\le u\le1/4+\delta/2$, over the same triangle
$r,t\ge0$, $r+t\le\delta$. All four factors are primes.
Integrating the length $(\delta-r-t)/2$ shows that this
contribution is at most
\begin{equation}\label{eq:quarters}
                 \frac{\delta^3}{(1/4-3\delta/2)^4}.
\end{equation}
At rank five the four smaller exponents differ by at most
$2\delta$. A triple of them has sum within $\delta$ of
$1/2$, placing all four within $O(\delta)$ of $1/6$.
The contribution is nonpositive and $O(\delta^4)$.
At rank six all six exponents are within $2\delta$ of
each other and all factors are primes. Choose the smallest
one and integrate the other five differences in
$[0,2\delta]$. The Jacobian $1/6$ cancels the six choices.
The contribution is at most
\begin{equation}\label{eq:sixths}
                        (2\delta)^5/(6\alpha^6).
\end{equation}

In \eqref{eq:mainmass} the area in $r,t$ is $\delta^2/2$
except over a range of $u$ of length at most $\delta$.
Throughout, $h_*(u\pm r)=1/u+O(\delta)$ since
$u\pm r\le2\alpha+O(\delta)$ and $u$ is bounded away
from zero. Thus
\begin{align*}
 U(\delta)&=6\delta^2\int_{2/7}^{1/3}\frac{du}{u^2(1/2-u)^2}
                         +O(\delta^3)\\
          &=(44+96\log(3/2))\delta^2+O(\delta^3).
\end{align*}

\subsect{The lower weight}
Fix the exponent $s$ of the composite factor in
\eqref{eq:lower}. For a pair of primes the smaller
exponent lies in one of
\[
       [\alpha,(s-g)/2),\qquad [s/2-\delta,s/2].
\]
The first interval has weight one and the second weight
$2/3$, since $W$ counts both orders. A product of three
primes is retained in full. Integrating the smaller
exponent with density $1/(t(s-t))$ gives
\begin{equation}\label{eq:lowmass}
 V(\delta)=\frac32\int_{1/2-\delta}^{1/2+\delta}
  \left(\log\frac{(s-\alpha)(s-g)}{\alpha(s+g)}
         +\frac23\log\frac{s+2\delta}{s-2\delta}
         +s h_3(s)\right)\frac{\dd s}{s(1-s)} .
\end{equation}
Here $g=\rho-1/2-\delta$. The first logarithm is
$\log(3/2)+O(\delta)$, the second is $O(\delta)$ and
$h_3(s)=O(\delta^2)$. This proves \eqref{eq:V}.

\begin{proof}[Completion of the proof of Theorem~\ref{th:envelopes}]
On dyads $x=X/2^i$, $i\ge1$, with $x\ge X\exp(-\sqrt L)$,
use the weights $P+\Mup$ and $P-\Mlo$.
Set both equal to $P$ below these dyads. Proposition~\ref{prop:sign}
gives the pointwise inequalities and \eqref{eq:weight},
using half the exponent margin, enough even for the full
dyad when $Q\le X^{1/2+\delta-\eps}$. Below the cutoff use
the same elementary divisor count as in
Section~\ref{sec:cubic}. The mass limits add up as claimed
since $\log x\sim L$ uniformly.

For each $q$ of interest only a bounded number of primes
dividing $q$ can exceed $x^\alpha$. Removing nonunits on
one dyad thus costs $O(x^{1-\alpha})$ before division by
$\varphi(q)$, by the bounded multiplicities. All smaller
integers below the cutoff together have mass $o(\pi(X))$.
Apply Markov's inequality to the two discrepancies with
the threshold $\pi(X)/(L\varphi(q))$. Taking the saving in
\eqref{eq:weight} larger than $A+3$ yields
\eqref{eq:bounds}.
\end{proof}

\section{Numerical bounds and their interpretation}\label{sec:constants}

Table~\ref{tab:values} gives one-sided bounds for the masses
in Theorem~\ref{th:envelopes}. Each row uses only rational
operations. We include the full rule for computing the table.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrr@{}}
 \toprule
 $\delta$ & Lower bound for $1-V(\delta)$&
              Upper bound for $1+U(\delta)$\\
 \midrule
 $1/4000$ & 0.99876721 & 1.00000523\\
 $0.001$ & 0.99487389 & 1.00008552\\
 $0.002$ & 0.98921998 & 1.00035366\\
 $0.003$ & 0.98302390 & 1.00082599\\
 $0.004$ & 0.97627000 & 1.00152985\\
 $0.005$ & 0.96894120 & 1.00249860\\
 $0.006$ & 0.96101885 & 1.00377193\\
 $0.007$ & 0.95248268 & 1.00539620\\
 $0.008$ & 0.94331059 & 1.00742480\\
 $0.009$ & 0.93347854 & 1.00991859\\
 $1/106$ & 0.92899994 & 1.01116261\\
 \bottomrule
\end{tabular}
\caption{Relative masses in the fixed range. The last row
requires a positive exponent margin in the modulus bound.}
\label{tab:values}
\end{table}

\subsect{Upper mass}
For $t\ge1$ put $w_0=(t-1)/(t+1)$ and
\[
  B(t)=2w_0\left(1+\frac{w_0^2}{3(1-w_0^2)}\right),\qquad
  F(s)=1+B\left(\max(1,(s-\alpha)/\alpha)\right).
\]
The odd power series for $\log t$ gives $\log t\le B(t)$.
Divide $[a_0,b_0]$ into $512$ equal intervals $[l,h]$.
For each take the following upper bound on its contribution
to \eqref{eq:mainmass}:
\[
    6(h-l)\frac{(\delta^2-(l+\delta-b_0)_+^2)
                        F(h+\delta) F(h)}
                 {(l^2-\delta^2)((1/2-h)^2-\delta^2)} .
\]
Indeed, at $u$ the area of the section in $r,t$ is
$(\delta^2-(u+\delta-b_0)_+^2)/2$. The numerators of
$h_*(u+r)$ and $h_*(u-r)$ after extracting their simple
denominators are bounded by $F(h+\delta)$ and $F(h)$.
Round each summand upwards to the next multiple of
$10^{-17}$, add \eqref{eq:quarters} and \eqref{eq:sixths},
and omit the nonpositive term at rank five.

\subsect{Lower mass}
For \eqref{eq:lowmass} divide $[1/2-\delta,1/2+\delta]$
into $512$ equal intervals $[l,h]$. Take
\[
 \frac{3(h-l)}{2\min(l(1-l),h(1-h))}
 \left(B\left(\frac{(h-\alpha)(h-g)}{\alpha(h+g)}\right)
       +\frac23 B\left(\frac{l+2\delta}{l-2\delta}\right)
       +\frac{h(h-3\alpha)_+^2}{12\alpha^3}\right).
\]
The first logarithm in \eqref{eq:lowmass} increases and
the second decreases. Round upwards as before.
Finally subtract the bound on $V$ from one and add the
bound on $U$ to one, rounding outwards at eight decimals.

To use an interior row at $Q=X^{1/2+\delta}$, relax its two
numerical bounds by any fixed positive amount. The integrals
are continuous in $\delta$ by dominated convergence, as the
boundaries have measure zero. Apply
Theorem~\ref{th:envelopes} with a slightly larger parameter
and the resulting positive margin. This justifies the
examples following that theorem.

\subsect{A finite-parameter consequence}
For $Q\to\infty$ in the fixed range, give $q\sim Q$,
$(q,a)=1$, probability proportional to $1/\varphi(q)$.
Then $\Ex Z_q(X)=o(1)$ by \eqref{eq:signed}, since the
normalizing sum is bounded below. The exceptional moduli
of \eqref{eq:bounds} have probability $o(1)$ and
$|Z_q(X)|\ll1$ throughout by Brun--Titchmarsh.
For every continuous convex function $f$ on the real line,
the chord between $-V$ and $U$ thus gives
\[
    \limsup_{X\to\infty}\Ex f(Z_q(X))
              \le \frac{U f(-V)+V f(U)}{U+V}.
\]
In particular the bounds for the absolute first and second
moments are $2UV/(U+V)$ and $UV$. They are increasing in
each of the two losses, so the table can be used directly.
This observation gives explicit constants without the extra
factor from the density estimate in Section~\ref{sec:cubic}.

\section{Choosing the closest partition}\label{sec:closest}

In the limit with a fixed exponent there is a further
choice. A more even central partition allows a smaller divisor
of the modulus in a theorem of Maynard. We quantify the
benefit of using the best split for each integer.

\begin{thm}\label{th:coefficient}
Let $Q=X^\theta$, $\theta=1/2+\delta$,
$0<\delta<1/106$, with probability on the moduli as in
Section~\ref{sec:constants}. Then as $\delta\to0^+$,
\begin{equation}\label{eq:leading}
  \limsup_{X\to\infty}\Ex |Z_q(X)|
  \le \frac{80}{3}\omega(5)(44+96\log(3/2))\,\delta^3+O(\delta^4),
\end{equation}
where $\omega$ is Buchstab's function. The coefficient is
between $1241$ and $1242$.
\end{thm}

\begin{proof}
\subsect{The distribution of a divisor of the modulus}
Let $b_*=(4-7\theta)/5=1/10-7\delta/5$.
For $0<c<b/2$ and $b$ close to $b_*$, the limiting
probability of having no divisor in $(X^c,X^b]$ is
\begin{equation}\label{eq:prob}
                    F_b(c)=\int_0^c\omega((\theta-t)/b)\frac{\dd t}b .
\end{equation}
In fact the absence of such a divisor means that the
product of the full prime powers of $q$ at primes
$\le X^b$ is at most $X^c$. Otherwise either a single
prime works or a first partial product crossing $X^c$
is at most $X^{2c}<X^b$.

Write $q=dn$ uniquely with $d\le X^c$ and $P^-(n)>X^b$.
Then $1/\varphi(n)=(1+o(1))/n$ and $(n,a)=1$.
Uniformly for these $d$,
\begin{equation}\label{eq:rough-mass}
   \sum_{\substack{n\sim Q/d\\ P^-(n)>X^b}}\frac1n
       =\frac{\log2}{b\log X}
           \left(\omega((\theta-\log_X d)/b)+o(1)\right).
\end{equation}
Here is a short derivation. Put $f(u)=\ind_{u\ge1}/u$,
with $f(0)=0$. Group $n$ by its bounded number $j$ of
prime factors, omitting squares at cost $O(X^{-b})$.
Use coordinates $\log_{X^b}p$ for the primes and the
argument of \eqref{eq:density} for the first $j-1$
coordinates. In the last dyad the prime number theorem
gives reciprocal mass $(\log2)/(b\,u\log X)$ to within
$o(1/\log X)$ at exponent $u$ bounded away from zero.
The resulting density is
$\omega=\sum_{j\ge1}f^{*j}/j!$ with continuous convolution.
Indeed multiplication by the sum of the coordinates gives
$u\omega(u)=1+\int_1^{u-1}\omega(v)\dd v$ for $u\ge2$,
and $u\omega(u)=1$ on $[1,2]$. Uniformity follows by
taking any subsequence on which $\log_X d$ converges.
Boundary strips at its limit have arbitrarily small
limiting measure, and $(\theta-c)/b>1$ stays away from one.

By expanding $d/\varphi(d)=\sum_{j\mid d}\mu^2(j)/\varphi(j)$,
\[
   \sum_{\substack{d\le T\\(d,a)=1}}\frac1{\varphi(d)}
          =C_a\log T+C_a'+o(1)
\]
for constants $C_a>0,C_a'$. This follows from harmonic
summation with the fixed coprimality condition, since
$\sum_j(1+\log j)/(j\varphi(j))<\infty$.
Thus the normalizing mass is asymptotic to $C_a\log2$.
Summing \eqref{eq:rough-mass} with weight $1/\varphi(d)$
over $(d,a)=1$ gives \eqref{eq:prob} by partial summation.

\subsect{Splitting the nonnegative weight}
Use a parameter $\Delta$ in place of $\delta$ in the
construction of $\Mup$, with $\delta<\Delta\le1/106$.
For $4\le k\le6$ let $\mathbf t$ be the list of the
$k$ prime exponents of a squarefree integer in its support,
all larger than $\alpha(\Delta)$. Its weight
$m_\Delta(\mathbf t)$ is computed by counting partitions
of those primes with costs $6,-24,120$ as in
Section~\ref{sec:signs}. On the corresponding simplexes
$\sum_i t_i=1$ introduce the positive measure
\[
      d\mu_\Delta(\mathbf t)=
      \frac{m_\Delta(\mathbf t)}{k!}
                 \frac{dt_1\cdots dt_{k-1}}{t_1\cdots t_k}.
\]
It has mass $U(\Delta)$. Define
\[
   \sigma(\mathbf t)=\min_{\varnothing\ne S\subsetneq\{1,\ldots,k\}}
              \left|\sum_{i\in S}t_i-\tfrac12\right|.
\]
We have $\sigma\le\Delta$ because there is a central
partition. The same holds for the actual lists of prime
exponents to base $x$ on $x<n\le2x$. We split the
nonnegative weight at the level of those lists. In
particular, we never remove an isolated positive term that
might have been needed to offset the rank-five term.

Choose $b<b_*$ close to $b_*$ and $\eta>0$ small enough
that $2(\delta+\Delta+\eta)<b$. Divide $[0,\Delta]$ into
finitely many subintervals. For a subinterval with upper
endpoint $u$, the part of $\Mup$ there has negligible
discrepancy on the moduli having a divisor
\begin{equation}\label{eq:divisor}
                          X^{\delta+u+\eta}<d\le X^b .
\end{equation}
Indeed use the dyads $x\ge X\exp(-\sqrt L)$ from
Section~\ref{sec:mass}. Work with ordered primes, dividing
by $k!$, and split by a subset attaining the minimum,
breaking ties by a fixed rule. All conditions on the
exponents are finite Boolean combinations of linear
inequalities. Use the grid of Section~\ref{sec:boxes},
now for prime variables. The squarefree condition can
be dropped within each count at negligible cost.
Group according to the chosen subset, of product scale
$N$ with $|\log_X N-1/2|\le u+o(1)$. Both groups have
bounded coefficients and satisfy \eqref{eq:sw}. For
$d\sim Q_1$, $q/d\sim Q_2$,
\[
       Q_1^{12}Q_2^7\ll X^{7\theta+5b},\qquad
       \log_X Q_2\le 1/2-u-\eta+o(1).
\]
Since $7\theta+5b<4$, these give fixed power margins in
$Q_1^{12}Q_2^7<x^{4-19\xi}$ and
$x^\xi Q_2<N<x^{1-6\xi}/Q_2$ for some $\xi>0$.
All the prime factors exceed $z_0$. Apply
\cite[Proposition 8.2]{MayI} and sum over boxes and dyads.
This proves the assertion, allowing repeated counting
of moduli in the upper bound.

For each modulus subtract from $P+\Mup$ just those
subintervals for which \eqref{eq:divisor} holds.
The resulting weight still majorizes $P$. Its discrepancy
costs an arbitrarily large logarithmic saving in total,
by the triangle inequality. As in Section~\ref{sec:cubic},
the positive prime error on the dyad is now bounded by
the discrepancy cost plus the remaining mass divided by
$\varphi(q)$. The limiting probability of retaining a
subinterval is $F_b(\delta+u+\eta)$. Sum the dyads,
use \eqref{eq:signed} to pass to absolute errors and
take the limit superior in $X$. Next let the mesh go
to zero, $\eta\downarrow0$, $b\uparrow b_*$ and
$\Delta\downarrow\delta$, in that order. Dominated
convergence applies since the boundaries have measure
zero. We obtain
\begin{equation}\label{eq:coefficient}
      \limsup_{X\to\infty}\Ex |Z_q(X)|
             \le 2\int F_{b_*}(\delta+\sigma(\mathbf t))
                          d\mu_\delta(\mathbf t).
\end{equation}

\subsect{The first term}
For $c\le 2\delta$ we have
$F_{b_*}(c)=10\omega(5)c+O(\delta^2)$ by the local
Lipschitz bound from the recurrence. To first order in
the mass $U$, only the four primes with exponents
$u+r,u-r,v+t,v-t$ of \eqref{eq:triangle} are needed.
The other contributions have mass $O(\delta^3)$, including
the terms with a composite block in \eqref{eq:mainmass},
since the extra density from that block is $O(\delta)$.
We may also keep just $2/7<u<1/3$ and the whole triangle
$r,t\ge0$, $r+t\le\delta$, at the same cost.
Here $\sigma=|r-t|$ since all other distances except
those of mixed pairs are bounded away from zero.
The density at fixed $u$ is independent of $r,t$ to
within $O(\delta)$. The triangle has area $\delta^2/2$
and
\[
             \int_{r,t\ge0,\ r+t\le\delta}|r-t|\dd r\dd t
                                      =\delta^3/6 .
\]
Thus $\delta+\sigma$ contributes $4\delta/3$ on average
to first order. Inserting \eqref{eq:U} proves
\eqref{eq:leading}.

For the numerical enclosure put $W_0(t)=t\omega(t)$.
Start with $W_0=1$ on $[1,2]$ and integrate
$W_0(t)/t$ with delay one in steps of $1/20000$ up to
five. On each step use the left and right endpoint bounds
for $W_0$ and $1/t$ in opposite orders, since $W_0$ is
nondecreasing. Round each increment outwards at $14$
decimal places. For $\log(3/2)$ take the first six terms
of $2\sum_{j\ge0}(1/5)^{2j+1}/(2j+1)$ and bound the tail
by the next term times $25/24$. This gives the stated
interval.
\end{proof}

\subsect{Acknowledgement}
I thank Runbo Li for suggesting that I study balanced
bilinear sums in a fixed residue class beyond the square
root for unrestricted moduli and for drawing my attention
to the application to products of primes.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature searches, code
and internal reviews. The supplement \texttt{PrimeProfiles.lean}
checks selected identities and inequalities. The script
\texttt{masses.py} reproduces the one-sided numerical
bounds. These checks do not establish the analytic estimates.
The proofs are proposed arguments. No part is claimed to
have been verified and understood by a human.

\end{document}